\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amssymb}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\usepackage{orcidlink}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,
  pdftitle={The smallest counterexamples to the Masuda--Zieve conjecture on permutation binomials},pdfauthor={Xiang Fan}}
\newtheorem{fact}{Fact}
\title[The smallest counterexamples to the Masuda--Zieve conjecture]{The smallest counterexamples to the Masuda--Zieve conjecture on permutation binomials}
\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{fanx8@mail.sysu.edu.cn}
\begin{document}
\maketitle

Let $p$ be a prime, let $m>n>0$ be integers, and let $a\in\mathbb{F}_p^\times$. Put
\[
 f(X)=X^m+aX^n,\qquad g=\gcd(m-n,p-1),\qquad R=(p-1)/g.
\]
Masuda and Zieve \cite[Introduction]{MZ} verified by computer that every permutation binomial $f$ over $\mathbb{F}_p$ with $p<10^5$ satisfies $g>p/(2\log p)$, where $\log$ denotes the natural logarithm. In \cite[Section~4]{MZ}, they conjectured that no permutation binomial over any prime field satisfies
\[
 g<\frac{p}{2\log p}.
\]
We call a monic permutation binomial satisfying this inequality a \emph{counterexample}. We record three results without proofs or computational details.

\begin{fact}\label{fact:example}
The integer $p_0=2158081$ is prime, and the binomial
\[
 F(X)=X^{71953}+578485X^{17}
\]
permutes $\mathbb{F}_{p_0}$ and violates the conjectured bound:
\[
 g=71936<\frac{p_0}{2\log p_0}=73984.2632\ldots\,.
\]
\end{fact}

\begin{fact}
An exhaustive computer search shows that every counterexample satisfying
\[
 p\leqslant14650735\qquad\text{or}\qquad R\leqslant33
\]
has $p=p_0$ and $R=30$. In particular, $p_0$ and $30$ are the smallest possible values of $p$ and $R$, respectively, among all counterexamples.
\end{fact}

\begin{fact}
Let $p=p_0$. The binomial $f(X)=X^m+aX^n$ (with integers $m>n>0$ and $a\in\mathbb{F}_p^\times$) is a counterexample if and only if $a^{30}=-1$, $\gcd(n,71936)=1$, and there exists an integer $c$ coprime to $30$ such that
\[
 m-n\equiv71936c\pmod{p-1},\qquad n\equiv17c\pmod{30}.
\]
Exactly $17203200$ ordered triples $(m\bmod (p-1),n\bmod (p-1),a)$ satisfy these conditions. For each such triple, the corresponding function on $\mathbb{F}_p$ is given by
\[
 f(x)=b^{-71953}F(bx^c)=x^{71953c}+578485b^{-71936}x^{17c},
\]
where $F$ is as in Fact~\ref{fact:example}, $b\in\mathbb{F}_p^\times$ satisfies $a=578485b^{-71936}$, and $c$ is a positive integer satisfying $17c\equiv n\pmod{p-1}$.
\end{fact}


\begin{thebibliography}{MZ09}
\bibitem[MZ09]{MZ}
Ariane~M. Masuda and Michael~E. Zieve, \emph{Permutation binomials over finite fields}, Trans. Amer. Math. Soc. \textbf{361} (2009), 4169--4180, \url{https://doi.org/10.1090/S0002-9947-09-04578-4}.
\end{thebibliography}
\end{document}